\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,mathrsfs,bm}
\usepackage{enumitem,microtype}
\usepackage[hmargin=1.04in,vmargin=0.98in,headheight=14pt]{geometry}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,shapes.misc}
\definecolor{ink}{HTML}{163E58}
\usepackage[colorlinks=true,allcolors=ink,bookmarksnumbered]{hyperref}
\newcommand{\DOI}[1]{\href{https://doi.org/#1}{doi:#1}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\allowdisplaybreaks[1]
\newcommand{\C}{\mathbb C}

\newcommand{\Z}{\mathbb Z}

\newcommand{\id}{\mathbf 1}

\newcommand{\Bell}{\operatorname{Bell}}
\newcommand{\HS}{\mathrm{HS}}
\definecolor{sea}{HTML}{147A78}
\definecolor{clay}{HTML}{B64927}
\hypersetup{pdftitle={Critical percolation on Riemann surfaces and the effect of a thin handle},pdfauthor={Yan Ru Pei},pdfkeywords={percolation, Riemann surfaces, plumbing, sewing, cluster connectivities}}
\title{\bfseries Critical percolation on Riemann surfaces\\and the effect of a thin handle}
\author{Yan Ru Pei\\[2pt]\small\texttt{yanrpei@gmail.com}}
\newcommand{\releaseDOI}{\\[2pt]\small\href{https://doi.org/10.5281/zenodo.25772014}{\nolinkurl{https://doi.org/10.5281/zenodo.25772014}}}
\date{December 2026\releaseDOI}
\begin{document}
\maketitle
\begin{abstract}
We study densities of exact cluster connections between marked points for critical triangular site percolation on closed Riemann surfaces. Sewing a handle at two further points changes a two-point density to first order by the sum of two four-point densities on the original surface, times the plumbing modulus to the power $5/48$ in unit two-point normalization. We give a joint formula for any finite number of handles, uniform in their twists and relative rates of degeneration. The densities admit expansions to every finite order in powers, angular modes and logarithms, including at nonseparating nodes. At positive collar width we give an absolutely convergent gluing formula for arbitrary finite graphs of surfaces. This last expansion uses connectivity records and Hilbert space coordinates. Identifying it with a sum over scaling fields remains a separate question.
\end{abstract}

\section{What a handle changes}\label{sec:intro}

Choose mesh sites near two points $a,b$ on a sphere and ask whether they belong to the same open cluster. Now make two small holes, at $h$ and $k$, and join them by a tube. A cluster at $a$ which previously missed $b$ can reach it by entering the tube at $h$ and leaving at $k$, or by taking the other direction. Each route suggests a four-point probability on the original sphere. Both probabilities enter with the same weight, and the formula holds with any number of handles already present.

The density $M_X$ on a closed Riemann surface $X$ refers to a finite list of distinct marked points with local holomorphic coordinates vanishing there, called frames. We take independent site percolation with parameter $1/2$ on the triangular meshes of Theorem~\ref{thm:intrinsic}. We ask that two marks be connected \emph{if and only if} they are in the same block of a prescribed partition. We exclude partitions containing singletons. For example, $ah\mid bk$ means one cluster containing $a,h$ and a different one containing $b,k$. Write $\pi_\delta(1)$ for the probability that a prescribed site reaches unit distance in the plane at mesh $\delta$. For $m$ marks in flat lattice coordinates the density of a partition $\Pi$ is
\[
 M_X(\Pi)=\lim_{\delta\to0}
 \frac{\mathbb P_\delta(\text{the marked sites have partition }\Pi)}
 {\pi_\delta(1)^m}.
\] In a prescribed frame $z$, a flat coordinate $w$ contributes the additional factor $|dw/dz|^x$ at the mark, where $x=5/48$.
Write $M_X(F)$ for the resulting linear functional on partition tests $F$ vanishing on singletons. An empty list has mass one. On a disjoint union take independent samples. Appendix~\ref{sec:foundation} gives the construction and its continuity.

Plumb two frames $z_h,z_k$ by the relation $z_hz_k=t$ on overlapping annuli. Equivalently, excise two disks of radius $\sqrt{|t|}$ and identify their circles by this relation. Retain the frames elsewhere. Write $X_t$ for the sewn surface and $C$ for the sphere two-point density at $0,\infty$ in the frames $z,1/z$.

\begin{theorem}[One handle]\label{thm:handle}
For four distinct framed points of a connected $X$, as $t\to0$,
\begin{equation}\label{eq:handle}
 M_{X_t}(ab)-M_X(ab)
 =\frac{|t|^x}{C}\bigl[M_X(ah\mid bk)+M_X(ak\mid bh)\bigr]
    +O(|t|^{x+\epsilon})
\end{equation}
for some $\epsilon>0$, uniformly in the twist. The coefficient is strictly positive. If $X$ has two components with $a,h$ on one and $b,k$ on the other, the coefficient is the product of the corresponding two-point densities divided by $C$.
\end{theorem}

The bar in \eqref{eq:handle} requires two distinct clusters. A cluster containing all four marks would already connect $a$ to $b$. The exponent is the one-arm exponent, although a successful passage requires two arms. Each arm runs to radius of order $\sqrt{|t|}$. We find the constant by using the same tube a second time between two spheres.

For instance, sewing $0$ to $\infty$ on the sphere in the standard frames gives the quotient of $\C^\times$ by multiplication by $t$. For the rectangular torus of aspect ratio $M/N$, take $t=e^{-2\pi M/N}$. The factor $e^{-5\pi M/(24N)}$ occurs in the Potts prediction of Javerzat, Picco and Santachiara \cite[Section 4, especially (4.4)--(4.5)]{JPS} in a short-distance coefficient at $q=1$. Formula~\eqref{eq:handle} keeps the marked positions on the normalization fixed as $t\to0$. We do not compare numerical amplitudes across the two limits. For the distinct question of free round annulus crossings, see the exact formulae of Sun, Xu and Zhuang \cite{SXZ}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[site/.style={circle,fill=ink,inner sep=1.6pt}]
\foreach \u in {0,5.8}{
\begin{scope}[shift={(\u,0)}]
\draw[ink!45,fill=ink!3] (0,0) ellipse (2.55 and 1.12);
\foreach \p/\n in {-2/a,2/b}{\node[site,label=below:$\n$] at (\p,0) {};}
\foreach \p/\n in {-.75/h,.75/k}{
\draw[ink,thick,fill=white] (\p,0) circle (.22);
\node at (\p,0) {$\n$};}
\end{scope}}
\draw[sea,line width=1.7pt] (-2,0) to[bend left=33] (-.95,.09);
\draw[clay,line width=1.7pt] (2,0) to[bend right=33] (.95,.09);
\draw[sea,line width=1.7pt] (3.8,0) .. controls (4.25,.91) and (6.45,.95) .. (6.55,.22);
\draw[clay,line width=1.7pt] (7.8,0) .. controls (7.35,-.91) and (5.15,-.95) .. (5.05,-.22);
\end{tikzpicture}
\caption{The contributing partitions before sewing. The circles indicate the ends to be joined. Each color represents one cluster.}
\label{fig:pairings}
\end{figure}

\subsection{Several handles}

Let $I$ be the ordinary marks and $E$ a nonempty finite collection of disjoint pairs of additional points, called ends. Take disjoint coordinate disks at all these points. For $A\subseteq E$, plumb exactly those pairs in $A$, using parameters $t_e$, to get $X_A$. Thus $X_\varnothing=X$ is the normalization. For a partition $P$ of the enlarged list define
\[
 D_E F(P)=\sum_{A\subseteq E}(-1)^{|E|-|A|}
 F\big((P\vee A)|_I\big).
\]
With two edges the difference takes the answer with both sewn, subtracts each single sewing, and adds the original answer. In each summand first join the two ends of each pair in $A$, then forget all ends. If an end is a singleton its edge cannot affect the restriction, so the two choices cancel. An ordinary singleton stays isolated. Hence $M_X(D_E F)$ is defined.

\begin{theorem}[Mixed difference]\label{thm:mixed}
On any fixed compact normalization, possibly disconnected, for $\|F\|_\infty\le1$ and some $\epsilon>0$,
\begin{equation}\label{eq:mixed}
 \sum_{A\subseteq E}(-1)^{|E|-|A|} M_{X_A}(F)
 =\left(\prod_{e\in E}\frac{|t_e|^x}{C}\right)
 \left[M_X(D_E F)+O\left(\sum_{e\in E}|t_e|^\epsilon\right)\right].
\end{equation}
The estimate is uniform in the twists and relative rates of approach to zero.
\end{theorem}

Theorem~\ref{thm:handle} follows by testing connection of two points. The only partitions for which the join changes the answer are the two shown in Figure~\ref{fig:pairings}. Positivity follows from Theorem~\ref{thm:intrinsic}. The alternating signs in \eqref{eq:mixed} isolate the simultaneous effect of all tubes. Without this subtraction even the second term for one tube could be larger than the effect of another.

\subsection{Expansions and gluing}

Write $\tau_e=-\log|t_e|$, $\theta_e=\arg t_e$. A term of order $\Re\rho$ has the form
\[
 p_{\rho,\ell,m}(\tau,\theta)=e^{-\rho\tau+i\ell\theta}\tau^m,\qquad
 \ell\in\Z,\quad m\in\Z_{\ge0}.
\]
We use the word order for the real part of the exponent, allowing complex $\rho$.

\begin{theorem}[All finite orders]\label{thm:orders}
For any finite graph of plumbings, including loops and parallel edges, the marked densities have expansions in each parameter with a common list of terms, finite through each real order and independent of the genera. The order-zero term is the capped value. The first possible positive order is $x$, with coefficient given by the one-edge case of \eqref{eq:mixed}. For positive cutoffs $L_e$ outside the real orders write $J_e$ for extraction and reconstruction below $L_e$. These operations commute. With all parameters sufficiently small and all other geometry fixed,
\[
 \left|\prod_{e\in B}(1-J_e) M_{X_E}(F)\right|
 \le K\prod_{e\in B}|t_e|^{L_e}
 \qquad(\varnothing\ne B\subseteq E).
\]
The corresponding rectangular truncation error is $O(\sum_e |t_e|^{L_e})$. Constants may depend on the cutoffs. In particular the coefficient of $\prod_e |t_e|^x$ is $C^{-|E|}M_X(D_EF)$.
\end{theorem}

For the next result a piece is a closed connected surface with disjoint parametrized closed unit disks for sewing, each with a little extra room. Marks and their frames stay clear of these disks. Pair all the disks and prescribe $0<|t_e|<1$ on each pair. Tag each pair by any integer $b_e\ge1$ for which $|t_e|<e^{-1/b_e}$. This supplies a fixed amount of room for the two ends. A port represents a connected component crossing a band at one end. The piece and the connector both see that component, so they can use the same label for it.

\begin{theorem}[Gluing at positive width]\label{thm:sewing}
One can assign real tensors to all pieces and matrices to all connectors, simultaneously for every finite sewing graph. Each half-edge carries a nonnegative integer $p$, a list of $p$ labels called ports, and an index $n\ge1$. A piece tensor $U$ is indexed by its incident $n$'s, for fixed counts, end tags and a partition of its ports and marks. A matrix $B$ on an ordered edge depends on the two counts, a partition of both port lists together, the parameter and the tag. Both kinds of arrays are square summable for fixed discrete data. For each ordinary partition $\Pi$ without singletons,
\begin{equation}\label{eq:full}
 M_{X_E}(\Pi)=
 \sum_{\substack{\text{counts, partitions, indices}\\
                  \text{join restricted to marks}=\Pi}}
      \prod_v U_v\prod_e B_e .
\end{equation}
The same port and index on a half-edge occur once on each side. The sum converges absolutely and its value is independent of the presentation of the framed surface.
\end{theorem}

For finite planar trees, Gandolfi \cite[Section 14.1]{Gand} gives an absolutely convergent sewing series in orthogonal coordinates at fixed collar widths. Here the pieces can have arbitrary genus and the sewing graph can have cycles, including edges from a piece to itself.

Local partitions may have singletons. Only the final test excludes them. The arrays in \eqref{eq:full} need not be canonical. In particular, Theorem~\ref{thm:sewing} leaves open whether one can sum the expansion in Theorem~\ref{thm:orders} at a fixed modulus.

\subsection{Earlier work and proof strategy}

Langlands, Pouliot and Saint-Aubin \cite[Sections 3.6--3.7]{LPS} proposed studying percolation on compact Riemann surfaces by lifting lattices through branched covers. We use their construction and the measurable gluing of the planar crossing field across smooth arcs \cite{SS}. The latter is crucial even for independent sites. Cutting the sample by deleting a row of sites can destroy a crossing with probability bounded away from zero. Instead we arrange for the lattice to agree exactly in a neighborhood of each cut.

Our three arguments make different uses of this agreement. In Section~\ref{sec:bridge} we put the same tube between two auxiliary spheres. The unknown law in its middle then cancels from the first coefficient. In Section~\ref{sec:orders} we match a whole matrix of different surfaces across a system of fixed annuli. Planar precedents include the cluster transfer rules of Jacobsen and Saleur \cite[Appendix A.1]{JS}, the transmitting components in the middle third of an annulus in Gandolfi \cite[Lemma 5.4 and Theorem 5.5]{Gand}, and the radial determinant method \cite{Radial,Sphere}. We use only the abstract determinant argument of \cite[Section 3]{Sphere}. The lattice estimates here come directly from independent triangular sites.

For a handle whose removal leaves the surface connected there are no two exterior pieces on opposite sides of one cut. We take two cuts and put an unmarked sphere with two holes between them. This reduces a nonseparating degeneration to a matrix estimate with \emph{two} simultaneous seams. For convergence at fixed width in Section~\ref{sec:glue}, we split each connector once more. In Liouville theory Guillarmou, Kupiainen, Rhodes and Vargas \cite[Lemma 7.2 and Remark 7.5]{GKRV} use an $L^2$ contraction bound and split loops for self-gluing. Here the additional band gives a uniform trace norm estimate, which prevents loss of the contraction in a limit of lattices. We must keep the same arrays available when the adjacent surfaces are replaced.

\section{A common lattice around the cut}\label{sec:charts}

We record the geometric construction once. A development is a holomorphic coordinate in which a regular portion of the triangular mesh is a piece of the plane grid. We shall prescribe developments on disjoint compact disks and annuli, allowing their planar images to overlap.

\begin{lemma}[Matching collars]\label{lem:charts}
On a finite catalogue of closed surfaces suppose we prescribe univalent holomorphic coordinates on neighborhoods of finitely many disjoint compact disks or annuli on each surface. On slightly smaller sets, these coordinates can be approximated smoothly by developments with a common triangular grid. Pieces can then be matched by equality of the developments in a collar. For any fixed finite collection of such gluings, the normalized densities tend to those for the prescribed conformal identifications, first taking the mesh to zero and then removing the chart approximation.
\end{lemma}

\begin{proof}
Use one face of the tetrahedron in Proposition~\ref{prop:lift}. Choose a common similarity taking every prescribed image inside that face. View its composition with each prescribed coordinate as a map to the Riemann sphere through a fixed conformal parametrization of the tetrahedron, choosing the pole away from the face patch. By the classical Runge approximation theorem for Riemann surfaces, allowing poles in every complementary component, one meromorphic function on each connected surface approximates the prescribed maps there. Approximate on slightly larger compact sets. Interior estimates give convergence with all derivatives on the desired sets. Injectivity on each smaller patch holds eventually, by local invertibility and compactness. The images of \emph{different} patches may coincide. A small generic target automorphism keeps critical values off the tetrahedron corners. Undo the common similarity.

At each fixed approximation, use the refinement in Proposition~\ref{prop:lift} which moves the branch values only on ramified sheets. The developed patches on unramified sheets then use precisely the same triangular grid, including its phase. The surgery may be performed along any simple lattice cycle in the matching annulus winding once. Such a cycle can be found in any fixed thin collar of the desired circle for fine enough mesh. Follow a fine polygonal approximation by nearest grid paths within $O(\delta)$ of the circle and split the resulting winding-one walk at repeated vertices. At least one simple cycle winds. Identifying by the same development across a whole overlap makes the continuum surface independent of this choice. The mesh near the cycle is an ordinary triangular mesh, with each site sampled once. The only exceptional points are inherited finite-angle cones. Theorem~\ref{thm:intrinsic} therefore gives convergence at this approximation.

To pass to the original coordinates, write $w_j$ for an approximating development and $z$ for the prescribed one. Near the cut, map the original piece to the approximating piece by $w_j^{-1}\circ z$. Interpolate smoothly to the identity on a larger collar in the original chart. These small perturbations of the identity agree at the seam in the glued coordinates. The pullbacks of complex structures converge smoothly. Mark frames converge as well, so Proposition~\ref{prop:families} applies. All collars in this argument have fixed positive width during these two limits.
\end{proof}

\section{The first term of a degeneration}\label{sec:bridge}

\subsection{A reference tube}

Fix the nonzero parameters before applying Lemma~\ref{lem:charts}. Write $s_e=|t_e|^{1/2}$, usually $s$. Choose $d>0$ small so that end disks of radius $10d$ and fixed neighborhoods of ordinary marks are disjoint. On the normalization prescribe the actual end coordinates on those disks. For each edge $e=hk$, take a reference sphere $Y_e$ with coordinates
\[
 z_h=z,\qquad z_k=t_e/z .
\]
Prescribe each of these developments on $2s\le |z_i|\le 8d$, $i=h,k$. The annuli are disjoint. Put reference marks at the poles of these two coordinates with frames $1/z_h,1/z_k$. Include the ordinary mark frames on all surfaces among the prescriptions.

In the common grid cut at radii close to $4s$ between $3s$ and $5s$. An absent edge retains the two original disks, called caps. A present edge replaces them by the middle of $Y_e$, called the bridge. The reference experiment uses this same bridge with the two exterior ends of $Y_e$. With the bridge present the reference density tends to $C|t_e|^x$, since the frame at zero is $z/t_e$. With the bridge removed and caps inserted we obtain two spheres. The density between the added center in each cap and its reference mark tends to $C$ on each sphere. These comparisons use mesh first and then chart accuracy. The subsequent estimates of errors as $s\to0$ use only the matched planar regions.

\subsection{Which arms have to occur?}

Couple all subsets of surgeries by common exterior sites, sampling the alternative fillings independently and reusing each whenever it occurs. Write $a_\delta=\pi_\delta(1)$. A nonzero mixed difference requires arms from every ordinary mark to a fixed positive distance in disjoint boxes. These cost $O(a_\delta^{|I|})$ by Lemma~\ref{lem:center}. The probability of an open crossing between radii $6s$ and $d$ in an end has mesh limsup $O(s^x)$. Indeed an arm from the center to $12s$ and an open circuit between $7s$ and $10s$ allow us to connect a crossing to the center, up to fixed changes to radii. Positive association and the Russo--Seymour--Welsh estimates (RSW) bound the crossing probability by a constant times $\pi_\delta(d)/\pi_\delta(12s)$.

If the mixed difference on a sample is nonzero, each edge can change its partition for at least one setting of the other edges. Delete the two fillings of this edge, retaining boundary sites. There must be at least two distinct components bearing ordinary marks incident to the two boundaries taken together. Otherwise no join can affect the partition. Each such component crosses an end annulus. If two occur at the same end, they give vertex-disjoint crossings and preclude an open circuit around the cut in a middle subannulus. The van den Berg--Kesten inequality bounds the two crossings by the square of the one-arm bound. Harris's inequality allows multiplication by the probability of circuit absence, a further factor $O(s^c)$ for some $c>0$ by disjoint RSW trials. If the crossings are at different ends their cost is $O(s^{2x})$ by independence. These necessary events concern disjoint annuli for different edges even when the witnessing settings of the other edges differ.

At each end use an outermost open circuit $T$ and an innermost open circuit $S$ around the cut in the respective bands
\[
 s^{1/3}\le |w|\le s^{1/4},\qquad
 s^{3/4}\le |w|\le s^{2/3}.
\]
For sufficiently small $s$ both bands lie in the matched region. Failure of a circuit on the two-end event gains another power by Harris's inequality. Thus discarding all samples with any failure costs, after normalization, at most
\begin{equation}\label{eq:error}
 O\left(\prod_{e\in E}s_e^{2x}\sum_{e\in E}s_e^c\right)
\end{equation}
in mesh limsup, reducing $c$ where necessary. We use the same estimate in the one-edge reference experiment.

\subsection{Removing the middle law}

Explore the two circuits at each end from opposite sides as in Lemma~\ref{lem:frontier}. Retain only successes. Record the exterior through $T$ and the bridge interior up to $S$, including the circuits. These give independent subprobability measures. Conditional on the records, the still unexamined annuli between $S$ and $T$ have independent product laws.

Let $P$ denote the exterior partition of the ordinary marks and the $T$ circuits, with one label per circuit. A cap changes no connection in $P$, since its only access is through a connected circuit. A bridge $hk$ joins its terminals if the two $S$ circuits connect in its interior and each connects to its $T$ in the intervening annulus. These tests suffice by concatenation and are necessary by cutting a crossing at its first and last circuit visits. Consequently the sample difference equals $D_E F(P)$ times the product of these bridge indicators. This identity still holds when a pair of terminals is already connected in the exterior.

In each planar cap take $o$ to be a lattice vertex tending to the development origin as the mesh goes to zero at fixed chart approximation. We then use continuity as the center tends to the prescribed mark. Let $p(T)=\mathbb P(H(o,T))$ be the probability that the center $o$ in a planar cap reaches the forced open circuit $T$. Fill the disk bounded by $S$, including $S$ and its exterior vertex neighbors, to form a set $B^+(S)$. Put $b(S)=\mathbb P(E(B^+(S),1))$ for ordinary fresh sites, with the notation of Lemma~\ref{lem:calibration}. The extra neighbors allow us to use the lemma with $S$ already open. After the last exit from the disk an open path must start at such a neighbor. Conversely one may cut an ordinary path from $B^+(S)$ at its last exit, or start it at its initial neighbor if it stays outside. Its remaining part attaches to $S$. Since $B^+(S)$ lies within $2s^{2/3}$ of $o$, taking $R=s^{1/3}/10$ in that lemma gives
\[
 \mathbb P(S\longleftrightarrow T\mid\text{records})
 = p(T)\,\frac{b(S)}{a_\delta}\,(1+O(s^c)).
\]
The event on the left uses the intervening annulus only.

For each edge $e=hk$ write
\[
 K_e=\mathbb E_{\rm in}\!\left[
 \id_{\{S_h\leftrightarrow S_k\}} b(S_h)b(S_k)\right],
 \qquad
 \mathcal L(G)=a_\delta^{-|I|-2|E|}
 \mathbb E_{\rm out}\!\left[G(P)\prod_h p(T_h)\right],
\]
where the product runs over ends. The inner expectation includes success at both inner searches for $e$. In particular $K_e$ is identical in the reference experiment and on our surface. The exterior expression for a test $G$ vanishing on singletons is exactly the capped density with centers inserted, restricted to success at all outer searches. Indeed each center must reach its circuit, independently given the exterior. Removing the restriction costs $O(\|G\|_\infty\sum_e s_e^c)$ in normalized mesh limsup. All centers and ordinary marks require arms to fixed distances, and circuit failure is decreasing. Thus $\mathcal L(|D_E F|)$ stays bounded, and the unrestricted density tends to $M_X(G)$ in the successive limits.

Denote the normalized coupled difference in developed frames by $\Delta_\delta$. The factorization gives
\begin{equation}\label{eq:middle}
 \left|\Delta_\delta-\Big(\prod_e K_e\Big)\mathcal L(D_E F)\right|
 \le C_1\Big(\prod_e K_e\Big)\mathcal L(|D_E F|)\sum_e s_e^c
       + \mathcal E_\delta ,
\end{equation}
where the mesh limsup of $\mathcal E_\delta$ satisfies \eqref{eq:error}. The absolute value inside $\mathcal L$ is important for signed tests.

\subsection{Calibration}

In the one-edge reference experiment use the indicator that the two reference marks connect. Only one capped partition contributes. Each reference mark belongs to a separate cluster with its own center. On that partition $D_E F=1$. Thus $\mathcal L(D_E F)=\mathcal L(|D_E F|)$ differs from $C^2$ by $O(s^c)$ in iterated limsup, whereas the left-hand density $\Delta_\delta$ tends to $Cs^{2x}$. For small $s$, the coefficient of $K_e$ in the main term of \eqref{eq:middle} is bounded below and the error proportional to $K_e$ can be absorbed. This first gives $K_e=O(s^{2x})$ in iterated limsup. Substitution gives
\[
 \limsup_{j\to\infty}\limsup_{\delta\to0}
 \left|s_e^{-2x}K_e-C^{-1}\right|\le C_2 s_e^c ,
\]
where $j$ indexes the chart approximations. Insert these estimates in \eqref{eq:middle}, remove the outer search restrictions and take the two limits. The frame corrections tend to one. This proves Theorem~\ref{thm:mixed}. The only estimates involving vanishing lengths took place in disjoint planar patches, so no comparison between different $s_e$ was used.

\section{Expansions at the boundary of moduli space}\label{sec:orders}

\subsection{A matrix of surfaces}

Cut between two groups of pieces along $k\ge1$ circles. Either group may be disconnected. A row $U$ has $k$ numbered disjoint closed unit coordinate disks, each with some room beyond its rim. Ordinary marks have disjoint coordinate disks of radii $l_i$ in the prescribed frames, clear of these disks. The prescribed partition on the row consists of private blocks of size at least two and $r$ numbered blocks of size at least one. A column $V$ has analogous data. Match numbered blocks across the cut and take zero for unequal counts. The final test requires distinct blocks to remain distinct. Write $H(U,V;T,\theta)$ for the resulting density with
\[
 z_j y_j=\tfrac14 e^{-T+i\theta},\qquad j=1,\ldots,k,\qquad T\ge0.
\]
Use costs $D_U=C_0^{\#\mathrm{marks}}\prod_i l_i^{-x}$, and similarly for $V$, for a sufficiently large absolute $C_0$.

\begin{proposition}\label{prop:matrix}
Through every real order $L\ge0$, $H$ has a finite expansion in $p_{\rho,\ell,m}(T,\theta)$ with $\Re\rho\ge0$ and remainder
\[
 O_{L,k}(D_U D_V e^{-(L+\eta_L)T}),\qquad \eta_L>0 .
\]
The list is common to all rows and columns. Coefficients are continuous on smoothly varying separated families. The truncation evaluated at $(a+b,u+v)$ as a matrix on $(U,a,u),(V,b,v)$ for $a,b\ge0$ has rank at most $B_{h,k}^2e^{2hL}$ for each $h>0$, with $B_{h,k}<\infty$. In sector $r$ every term satisfies $\Re\rho\ge c_k r^2-C_k$.
\end{proposition}

\begin{proof}
Fix $n\ge1$ and $h>0$. We require a single transfer for each finite submatrix at $T=nh+a+b$, $\theta=u+v$. In the row and column respectively use
\[
 w=\frac{e^{-a+iu}}{2z},\qquad w=2e^{nh+b-iv}y .
\]
Equality of the two coordinates gives precisely the desired parameter. Attach the row inside $|w|=1$ and the column outside $|w|=e^{nh}$. Each prescription is univalent near its rim and stays inside the appropriate unit disk. Include the mark frames among the developments. Lemma~\ref{lem:charts} supplies the same $k$ planar annuli over the whole finite matrix. At each approximation the row mesh depends only on the row and the column mesh only on the column.

\paragraph{A crossing estimate.}
We use the whole-band conditioning of Gandolfi \cite[Sections 4.1 and 5]{Gand}. Keep the middle third in log radius of each of the $n$ steps of length $h$. A layer comprises all $k$ bands at one step. Assign each site to one layer or gap and keep the adjacencies across their boundaries. At fine mesh an edge cannot skip a region. Let $W$ be the layer configuration and $K$ the total number of its open components touching both frontiers of their band, where frontier sites are adjacent to the next region on the indicated side. We need
\begin{equation}\label{eq:tail}
 \mathbb P(K\ge p)\le C_{h,k}\exp(-c_{h,k}p^2).
\end{equation}
Here is a mesh version of the quadratic crossing cost of Aizenman \cite[Section 3]{Aiz}. In one band of typical radius $R$ fit $J=\lfloor\epsilon p\rfloor$ disjoint subbands of width comparable to $R/J$, with gaps. Cover the middle circle of each by $O_h(J)$ small balls of radius comparable to $R/J$, leaving room for doubled balls within the subband. A path through the band crosses a doubled-radius annulus of a ball it hits there. For $p$ disjoint paths and any allocation of the hits among balls, disjoint occurrence has probability at most $(1-c)^p$ by the van den Berg--Kesten inequality and RSW for a closed circuit. This argument allows overlapping balls. The number of allocations is at most $\binom{p+C_hJ}{C_hJ}$ for integral $C_h$. Choose $\epsilon$ small enough that the product is exponentially small in $p$. The $J$ subbands are independent. The mesh permits the required margins since the frontier size bounds $p$ by $C_h R/\delta$ when the event is possible. Adjust constants for bounded $p$ and sum over the $k$ bands to get \eqref{eq:tail}.

\paragraph{The record.}
As in the cluster transfer rule of Jacobsen and Saleur \cite[Appendix A.1]{JS}, keep $W$ and a partition of the $K$ transmitting components according to their actual connections through the processed region. A component touching just the outer frontier has no past connection. Hence the record determines all connectivity there, even for a nonplanar past. Flag the classes containing marks, group flagged classes by required equality, and order the $r$ shared demands. For given $W$ the number of possibilities is at most
\[
 A(K)=\Bell(K)^2\,2^K\sum_{r=0}^K(K)_r ,
\]
with falling factorials. We use the layer law times counting measure on this list. Its mass is uniformly bounded by \eqref{eq:tail}, since $\log A(K)=O((K+1)\log(K+2))$.

Process the intervening gap and the next layer with fresh sites. Merge classes according to actual connectivity, rejecting merger of different demands. A class carrying a demand can be lost only if the demand is private and all of it now belongs to that single disappearing class. Make these tests before dropping any classes, including on the initial row. Every row mark has already been seen. At the last frontier join to the whole column and check the remaining partition. These rules implement the exact verdict since no path from the processed region can bypass the frontier.

For specified next $W$, integrating the indicator of each output record over the gap gives a kernel bounded by one relative to the next record measure. Thus each intervening map has Hilbert--Schmidt norm at most $B_{h,k}$, enlarging the constant if needed. The initial density and the final test have $L^2$ norms in normalized mesh limsup at most a constant depending on $h,k$ times $D_U,D_V$, respectively. Every surviving mark requires an arm in its own disk to a fixed fraction of $l_i$, disjoint from the common bands. Apply Lemma~\ref{lem:center} to these independent boxes. This estimate includes empty lists.

\paragraph{From the matrix to orders.}
The product of the first $s$ singular values of one map is at most $(B_{h,k}/\sqrt{s})^s$ by the arithmetic-geometric mean inequality. Applying exterior powers to $n-1$ maps and passing to the two limits gives
\begin{equation}\label{eq:minor}
 |\det[H(U_i,V_j;nh+a_i+b_j,u_i+v_j)]_{i,j=1}^s|
 \le C_{h,k}^s\prod_{i=1}^s(D_{U_i}D_{V_i})
       \left(\frac{B_{h,k}}{\sqrt s}\right)^{(n-1)s}.
\end{equation}
Each shared block requires a different transmission in every layer. Thus the entry divided by its costs is also bounded by $\min(1,C_{h,k}e^{-c_{h,k}r^2})^n$, up to a constant.

We give the details of how to apply the radial argument of \cite[Section 3]{Sphere}, following \cite{Radial}. Divide by the costs. The resulting bounded rectangular array is continuous in each pair of offsets by Proposition~\ref{prop:families}. Arbitrary extra shifts and angles at both ends are included in \eqref{eq:minor}. In particular any scalar pairing $c_n$ against two $\ell^1$ mixtures satisfies the same exponential bound on its Hankel minors, by multilinearity and the extra offsets $ih,jh$. The $n$-th root limsup of a size-$s$ minor is at most $(B_{h,k}/\sqrt{s})^s$. Hadamard's criterion \cite[Theorem 2.3]{B} gives meromorphic continuation of $\sum_{n\ge1} c_n z^n$ with at most $s-1$ poles counted with multiplicity inside radius $\sqrt s/B_{h,k}$. Indeed the product of the first $s$ successive radii is the reciprocal of the minor limsup and the radii are nondecreasing.

The union of poles in a smaller disk obeys the same bound, taking the highest order at each pole. For finitely many pairs of mixtures include the cross pairings. A generic linear combination at either end retains every highest principal coefficient, since each is a nonzero bilinear polynomial. Any violation has a finite witness. Cancel the common poles by a polynomial. Cauchy's bound for the cleared coefficients on a smaller circle and uniform boundedness on the two $\ell^1$ spaces give the bound in entry supremum norm. Thus removing principal parts gives a uniform exponential error on the grid.

For clarity, two distinct finiteness issues remain in moving off the grid. A pole $1/\lambda$ contributes $\lambda^n$ times a polynomial in $n$ with continuous coefficients in a residual time and angle. Writing $e^{h\sigma}=\lambda$ and using $T=nh+a$ gives $e^{\sigma T}$ times a polynomial in $T$ with $h$-periodic coefficients in $a$, by comparing on $h\le a\le2h$. Their translates in time and angle have finite span. Indeed isolate the base by polynomials in the forward shift killing the other bases. Descend in polynomial degree $j$, applying the $j$-th power of the shift minus $\lambda$ and removing the separated exponential in the offsets. After division by $\lambda^n$ this leaves the translated coefficient times a nonzero constant, known higher-degree terms in a fixed finite-dimensional space, and $o(1)$. Infinite span modulo this space would give arbitrarily large identity minors in the limit by finite linear combinations of evaluations annihilating that space. By \eqref{eq:minor} this requires $|\lambda|\le B_{h,k}/\sqrt s$ for arbitrarily large $s$. Finite translation span on the two circles gives finite Fourier support. This recovers the individual continuous expansions.

Finally take finitely many probes with all offsets and the truncation through $L$. If its translated rank is $s>0$, translation by $h$ acts invertibly on the column space, with eigenvalues $e^{-h\rho}$. An invertible $s$-minor after $n$ steps has determinant at least a fixed positive multiple of $e^{-Lnhs}$ in modulus. Its inverse grows at most polynomially in $n$ times $e^{Lnh}$. The exponentially smaller remainder therefore changes the determinant by a factor $1+o(1)$. Comparison with \eqref{eq:minor} gives the asserted rank bound. Translation separates distinct characters and all powers up to the largest degree at each character by finite interpolation. A larger total list would have a finite witness. Choose a pole-free circle in the resulting gap above $L$ to recover the uniform remainder. The continuity argument applies without division on local families of bounded cost. The bound in $r$ follows from the separate crossing estimate by uniqueness, taking $h=1$.
\end{proof}

\subsection{One cut on a connected surface}

The limit of the matrix in Proposition~\ref{prop:matrix} as $T\to\infty$ is its capped value. Sum \eqref{eq:mixed} over all subsets with the other edges absent, including the capped term for the empty subset. This gives the product of private expectations when $r=0$ and zero otherwise. Uniqueness leaves only this constant at real order zero.

To reach a nonseparating cut take $k=2$. Use the unmarked sphere with coordinates $z_1=z,z_2=4/z$ for the row. The two unit disks are disjoint. The column contains the whole normalization and the two end disks. Eliminating $z$ in the intervening annulus gives exactly
\[
 y_1y_2=t=\tfrac1{64}e^{-2T+2i\theta}.
\]
Since the sphere has no marks, the answer is $\pi$-periodic in $\theta$. Odd frequencies vanish by uniqueness. Consequently the terms in the variable $t$ are
\[
 |t|^{\rho/2} e^{i(\ell/2)\arg t}(\log|t|)^j,\qquad
 \ell\ \text{even},\quad 0\le j\le m .
\]
There is no square-root ambiguity. The list through real order $L$ comes from the matrix list through $2L$. Theorem~\ref{thm:mixed} identifies the term of order $x$ and excludes other positive terms through that order. The example in Theorem~\ref{thm:handle} shows that the term occurs.

\subsection{Several cuts}

\begin{proof}[Proof of Theorem~\ref{thm:orders}]
Rescale all the disjoint end disks to unit size, which only rescales the parameters by fixed factors. Work on $0<|t_e|\le 1/64$. In each variable put all the other sewings in the column. They leave its two required disks and the ordinary mark disks intact. Thus the one-variable estimates hold with the same costs uniformly over the other variables. This uniformity lets us use the simultaneous extraction argument of \cite[Section 3]{Sphere}. We give the estimates since separate asymptotics alone would leave a gap for widely unequal lengths.

For a term of real order $a$ below a strict cutoff $R$, extract its coefficient by finitely many evaluations on $[U,U+1]\times\mathbb S^1$ in log depth and twist. On the untranslated interval use an invertible evaluation matrix, available by linear independence. Undo the polynomial translation and the exponential. The resulting extractor has norm $O((1+U)^m e^{aU})$ for some $m$ and its error is $O((1+U)^m e^{-(R-a)U})$. For a set of extractions of total real order $A$ choose $R>A$. Changing their common $U$ by at most one changes their product applied to the density by at most a polynomial times $e^{-(R-A)U}$. Change one slot at a time, applying the difference first and estimating the remaining norms. Telescoping gives a uniform limit with the same error. The same comparison gives independence of $R$.

To expand this limit in a further depth $\tau$ with error $O(e^{-L\tau})$, choose strict cutoffs $N>A+L$, $R>A+N+L+1$. Approximate the product at $U=\tau$, then expand the original density through $N$ in the further variable. Its remainder costs at most a polynomial times $e^{-(N-A)U}$. For each retained term of order $a$ replace its coefficient by the additional extractor at $R$ and pass to the enlarged product limit. Both errors before reconstruction are at most a polynomial times $e^{-(R-A-a)U}$. Hence the successive coefficients are exactly the joint ones, in any order.

Write $R_e(L)=1-J_e(L)$ and in a product indexed by $B$ split
\[
 R_e(L_e)=R_e(K_e)+J_e(K_e)-J_e(L_e),
 \qquad K_e>|B|L_e
\]
with strict cutoffs. Extract the finite bands first. Their powers absorb all logarithms at the smaller cutoffs. Among the remaining high remainders keep any one, say $f$, and expand the others as differences. All partial coefficients satisfy the $f$ estimate $O(e^{-K_f\tau_f})$, and every reconstructed monomial is bounded since order zero is constant. Take the minimum over $f$. The maximum of $K_f\tau_f$ dominates the sum of $L_f\tau_f$ over the remaining slots. This proves the mixed bound, including on partial coefficients. Expanding the product of $J_e+R_e$ gives the rectangular error.

Finally the mixed difference annihilates terms constant in any slot. Taking cutoffs in the gap just above $x$, dividing by $\prod_e|t_e|^x$ and using the mixed estimates leaves only the coefficient of this product. Equation~\eqref{eq:mixed} gives its value.
\end{proof}

\section{An absolutely convergent gluing formula}\label{sec:glue}

\subsection{The finite lattice}

We adapt the factorization through transmitting components in \cite[Proposition 5.3 through Theorem 5.5]{Gand} to all incident ends at once. Fix finitely many pieces and connectors as in Theorem~\ref{thm:sewing}. Allow arbitrary copies of each. Write $d=1/b$ for the width supplied by a tag. At each end measure depth from the unit rim in its own chart. Match the piece to its connector at depth $d/10$. Place an end band at depths $[2d/10,3d/10]$. The connector is a portion of the reference sphere in coordinates $z,y=t/z$. Give it a third band of half-width $d/20$ about depth $-\tfrac12\log|t|$ in the $z$ chart. All three bands are disjoint with room to spare.

Apply Lemma~\ref{lem:charts}, prescribing each end coordinate across the cut, the gap and the whole end band with slack, and the middle coordinate on its own annulus. Include the mark disks. The end grids, their adjacencies and the band laws are common at fixed tag. Give each occurrence of a piece or connector its own copy of the mesh with fresh variables. This finite construction works for multiple prescribed gluings at once. When both ends lie on the same piece we use two different disjoint patches of its mesh.

On each band retain its entire sample $W$ and number its $p$ transmitting components deterministically in the grid. Call these components ports. Let $\mu_p$ be the subprobability law on configurations with count $p$. Conditional on all the bands the remaining regions are independent. They consist of one region per piece, including the gaps up to its end bands, and two gaps per connector. Each region sees its incident bands with their full induced graphs and the edges joining it to those bands. Save the resulting partition of its ports and marks. A component meeting just one side of a band can only affect the region on that side. Every path passing through the band uses a port. Thus joining the partitions along equally numbered ports and restricting to the marks gives the exact global partition. Integrate each band sample just once.

At a piece require in addition an open arm in every mark disk to one third its radius, with rounding slack. These tests are necessary for a final verdict without singletons. For each piece partition let $U$ be its conditional probability together with those arms, divided by $a_\delta$ per mark. For every gap take its conditional partition probability. Each is a vector in the real Hilbert tensor product of the incident $L^2(\mu_p)$ spaces. For a piece with mark cost $D$ as in Proposition~\ref{prop:matrix}, or a gap with $D=1$, its norm is at most
\begin{equation}\label{eq:portcost}
 D\prod_{\text{incident bands}} w_b(p),\qquad
 w_b(p)=C_b e^{-c_b p^2}.
\end{equation}
Indeed the independent mark boxes give the factor $D$ and \eqref{eq:tail} bounds the square root of each band mass. The middle band has fixed logarithmic width for given $b$, with its radius fixed before the mesh limit. These constants work for the finite collection at sufficiently high chart accuracy and sufficiently small mesh, with thresholds allowed to depend on that collection.

\subsection{Keeping the contraction in the limit}

Fix end counts $p,q$ and a connector partition $Q$. Integrate the two gap factors over the middle band, summing over its count $m$ and the gap partitions inducing $Q$ on the two outer lists. This produces a matrix $B$ between the end spaces. The split into two maps plays the same role as the split of a loop in \cite[Remark 7.5]{GKRV}. The product of two Hilbert--Schmidt maps is trace class. Thus
\begin{align}
 \|B\|_1
 &\le w_b(p)w_b(q)\sum_{m\ge0}\Bell(p+m)\Bell(q+m)w_b(m)^2
 \notag\\
 &\le W_b(p)W_b(q),\qquad W_b(j)=C'_b e^{-c'_b j^2}.\label{eq:trace}
\end{align}
The last estimate uses $\log\Bell(n)\le n\log(n+1)$, bounded by any positive multiple of $n^2$ plus a constant.

Choose orthonormal coordinates in the real band spaces. At fixed counts and partitions the absolute sum over all Hilbert indices is bounded by the product of the tensor norms, using Hilbert--Schmidt norms for the connectors. Apply Cauchy--Schwarz between the product of piece tensors and the product of connector matrices on all the half-edge indices. Within each product the sets of indices are disjoint. A loop uses two different slots of its piece. For a fixed graph the numbers of local partitions cost at most a Bell number at every piece and connector. The Gaussian estimates absorb their product with room to spare, so the count tails are uniformly summable.

\subsection{One choice for all graphs}

First restrict $t$ for each $b$ to a countable dense subset of its allowed region and enumerate all requests $(b,t,p,q,Q)$. Keep all pieces. For a finite lattice construction embed the end spaces into copies of $\ell^2$ with a common choice per $(b,p)$. For the request of index $i$, at each $j\ge i$ require the first $2j^2$ coordinates at its two ends to contain the respective first $j$ singular vectors for nonzero singular values. This is possible simultaneously. In any one space the first $j$ requests involve at most $2j^2$ such vectors. Choose consistent lists so the spans increase and take an orthonormal basis adapted to them, padding with zero coordinates as needed. Let $P_j$ project on those $2j^2$ coordinates. By \eqref{eq:trace},
\[
 \|B-P_jBP_j\|_{\HS}\le 2W_b(p)W_b(q)/\sqrt j,\qquad j\ge i .
\]
Indeed the square sum of singular values beyond $j$ is at most the squared trace norm divided by $j$. This is where the middle band is used. A Hilbert--Schmidt bound alone gives no such uniform tail.

For the piece tensors take the weakly compact balls in \eqref{eq:portcost}. For each connector take the Hilbert--Schmidt ball of radius $W_b(p)W_b(q)$ subject to these projection inequalities. It is compact in norm by uniform finite-dimensional approximation and closedness. Form the compact product of all these sets, choosing representatives of the smooth surfaces with charts. Each fixed graph evaluation is continuous on it. Cut off the count tails uniformly. For the remaining terms replace every connector by a finite projection with uniformly small error using the product estimate. The result is a polynomial in finitely many coordinates, also for repeated copies.

Impose the equalities \eqref{eq:full} to every positive tolerance. Any finite list of the resulting closed conditions is met by the finite construction. Only finitely many kinds of pieces and connectors are needed. Use the common bases above, put zero in unused slots, and take mesh and chart errors sufficiently small. The marked densities converge by Theorem~\ref{thm:intrinsic} and Lemma~\ref{lem:charts}. The finite intersection property gives a single system realizing every equality on the dense parameter sets.

For each further allowed $t$, approach it by a sequence in the corresponding dense set. Choose one weakly convergent subsequence of its matrices in Hilbert--Schmidt space simultaneously over $p,q,Q$, by separability and a countable diagonal. Preserve the same Hilbert--Schmidt bounds. The scalar equalities persist by changing one edge at a time. For fixed other factors each contraction is a bounded linear functional in that matrix, with uniformly summable count tails. On the geometric side, a small change of parameter is a rotation and dilation on a buffer interpolated to the identity on one side, so Proposition~\ref{prop:families} applies. This argument covers repeated occurrences of the same new parameter without requiring joint weak continuity. It proves Theorem~\ref{thm:sewing}.

In particular take disjoint annular neighborhoods of analytic cuts avoiding the marks. On $r<|z|<R$ choose $r<r_1<R_1<R$, using $z/R_1$ and $r_1/z$ as end coordinates on the retained pieces and filling toward zero on both. Their parameter $r_1/R_1$ restores the original annulus. The scalar answer is intrinsic even though individual tensor entries may depend on every auxiliary choice.

\subsection{The field question}

The finite-order expansion controls a remainder at each prescribed cutoff. The constants can grow with that cutoff. The positive-width sum instead controls the number of crossings and the approximation of the connectors in Hilbert space. A field expansion would require control of the projections onto scaling modes and of contributions decaying faster than every power. It also requires deciding which local states different topologies detect. Related questions of field content occur in the conjectural higher-genus expansions of Roux, Jacobsen and Saleur \cite[Section 2.1 and (3.17)--(3.21)]{RJS} and in the program for conformal loop ensembles described in \cite[Section 1.5]{CLE}.

\appendix
\section{Intrinsic marked densities on compact surfaces}\label{sec:foundation}

The percolation input to sewing must apply to different lattices on the
same surface. In particular, we will want literal agreement of lattices
in a collar while allowing very different flat coordinates elsewhere.
We first give a criterion for this freedom and then construct meshes
satisfying it. The idea of lifting lattices by branched covers of the
sphere goes back to Langlands, Pouliot and Saint-Aubin
\cite[\S\S3.6--3.7]{LPS}.

Let $X$ be a compact Riemann surface without boundary, with finitely
many distinct marks $a_i$, $i\in I$, and local holomorphic coordinates
$z_i$ vanishing at the marks. We call these coordinates frames.
Put $x=5/48$. On a triangular mesh, independently open each site with
probability $1/2$. The partition $P_\delta$ of the approximating marked
vertices records membership in the same open cluster, with each closed
marked vertex a singleton. A test $F$ is a function of this partition
vanishing whenever it contains a singleton. Thus a single isolated mark
discards the entire sample. In the plane, $\pi_\delta(R)$ denotes the
probability of an open path from a given vertex to Euclidean distance
at least $R$ on the triangular lattice of mesh $\delta$, including both
end sites.

Here are the mesh hypotheses on a connected $X$. Use a fixed smooth
metric in its conformal class to measure convergence on $X$.
\begin{enumerate}
\item Off a finite exceptional set $Z$ disjoint from the marks, take a
flat conformal atlas with Euclidean isometries as transitions. Call its
charts developments and write $w_i$ for one near $a_i$.
\item On relatively compact regular disks small enough, the mesh is
exactly planar in moving developments of mesh $\delta\to0$, with lattice
isometries on overlaps. The maps and inverses converge locally uniformly
to the indicated developments. It suffices to have this on a cover with
room to shrink each testing disk. The meshes are embedded triangulations
with vanishing maximum face diameter in the fixed topology. The marked
vertices tend to $a_i$. All sites are independent, including those over
different sheets of a covering.
\item In each sufficiently small prescribed neighborhood of each point
of $Z$ we can choose arbitrarily many fixed, mutually separated annular
bands about that point. In each band a circuit of closed sites separating
its two sides has probability bounded below in the mesh liminf by a
positive constant independent of the number of bands.
\end{enumerate}
The last condition holds at every finite positive cone angle. Take a
chain of thin rectangles following a simple polygon once around a
regular subannulus of the cone. Extend successive rectangles through
their transverse junctions so that their long crossings must meet.
They force a closed walk of winding number one, hence a separating
circuit. Similar copies on separated scales have the same crossing
bounds by Russo--Seymour--Welsh (RSW) and Harris association, in the
critical triangular-site setting of \cite[\S2.1]{GPSpiv}. The
rectangles use only injective patches, and strict overlaps persist in
the moving charts for each fixed finite list. The same argument works
at an ordinary point added to $Z$.

\begin{theorem}\label{thm:intrinsic}
Every such marked $X$ admits these meshes. For any sequence satisfying
the hypotheses the limit
\begin{equation}\label{eq:intrinsic}
 M_X(F)=
 \left(\prod_{i\in I}\left|\frac{dw_i}{dz_i}(a_i)\right|^x\right)
 \lim_{\delta\to0}\frac{\mathbb E F(P_\delta)}
                         {\pi_\delta(1)^{|I|}}
\end{equation}
exists and is independent of the presentation. On connected $X$ its
masses on exact partitions without singletons are finite and strictly
positive.
Changing $z_i$ to $\widetilde z_i$ multiplies the answer by
$\prod_i |(d\widetilde z_i/dz_i)(a_i)|^{-x}$.
The measures vary continuously in smooth marked families away from
collisions. For a finite disjoint union take independent components
and the product measure on their partitions. A block meeting two
components has mass zero. The empty partition has mass one when
$I$ is empty.
\end{theorem}

In the plane, Camia \cite[Theorem 1.1 and proof of Theorem 1.5, (2.46)--(2.59)]{CamiaPlane}
uses the one-arm normalization and treats the two-pair comparison.
Gandolfi \cite[Lemma 11.1, (11.7)--(11.8)]{GandI} treats arbitrary exact partitions without singletons in the plane and analytic Jordan domains with separated closed-circuit tests. The extension in \cite[Theorem 11.1 and Section 11.3]{GandIII} allows labelled arcs and closed holes and gives continuity on protected families. We give the point comparison for
arbitrary exterior connections, including those through handles.
We replace each point by a small disk and test connections by
finitely many planar crossings. The main
difficulty is that an exact partition is not increasing. A pair of
disk sizes will give the correct label on the smaller event and a
bound on the excess mass on the larger event.

\subsection{Planar crossings and the cost of a point}

We use the joint quad-crossing field of critical triangular sites.
A quad is a topological quadrilateral with a specified pair of
opposite sides to be joined. A field records the closed hereditary
set of crossed quads. We recall the precise planar inputs.
Schramm and Smirnov \cite[Theorems 1.13, 1.19 and Corollary 5.2]{SS}
give the compact metrizable field space, continuous restriction,
factorization across finite-length cuts with finitely many double
points, and the fixed-quad convergence criterion. In particular,
crossed quads in the limit admit approximating crossed quads and any
converging sequence of crossed quads has a crossed limit in the domain.
For uniqueness and conformal invariance of the joint field on simply
connected domains we use Garban, Pete and Schramm
\cite[\S2.3, pp.~21--22]{GPSpiv}. We also use the alternating four-arm
bound of \cite[Assumption 1.1, (1.3), and Appendix B]{SS}. At fixed
outer radius the mesh limsup of the probability of four disjoint
alternating arms from radius $r$ is $o(r)$ as $r\downarrow0$.

For the finite tests we use the networks of Garban, Pete and Schramm
\cite[Definitions 3.2, 6.6--6.8 and Proposition 6.9]{GPSnc}.
Take a permitted grid square $Q$ compact in a larger planar domain,
two fixed points inside it, and a dyadic size $d$ below their separation
threshold, including separation from the boundary. The terminal at a
point is the square of side $d$ centered on its half-open grid cell of
side $d/2$. It has margin at least $d/4$ about the point. The open edge
test asks for a crossed quad with its end sides strictly inside the two
terminals, staying inside $Q$ with the prescribed clearance $d$ from
its boundary. This is a function of the limiting field. For these fixed
parameters the discrete test converges jointly with the field to that
function, hence so does any fixed finite list. At finite mesh a path
with strict room inside the inset and at its ends gives the test by
thickening a simple subpath in its open hexagons. A witnessed crossing
in turn gives a path of adjacent open sites, with at most a mesh-sized
rounding at the ends. All uses below leave room for this rounding.

\begin{lemma}\label{lem:frontier}
In a planar annulus of radii $a<b$, with mesh sufficiently small
compared with $a$, a surrounding open circuit can be sought from
either side. On success the search leaves the sites strictly on the
opposite side of the circuit unexamined and fresh. Failure is decreasing
in the open sites and has probability at most $C(a/b)^c$, with
$c>0$. The search uses only sites of the annulus.
\end{lemma}

\begin{proof}
Treat the starting side as a connected closed seed for exploration
only. Test its neighbors in the annulus, adjoining every closed site
found, and continue until the invaded set touches the opposite side
or its boundary has been tested. Use vertex layers on both rims with
one mesh of slack. If a band is too thin for this slack declare failure, increasing the constant in the bound. Otherwise failure is passage of this closed invasion to the
other rim. On success trace the boundary facing the opposite side.
Consecutive outside neighbors along the boundary are equal or adjacent
by triangulation. They are tested open sites and form a surrounding
walk, from which we extract a simple separating circuit. Equivalently
one can trace the boundary of the union of the invaded hexagons facing
the other rim. The invaded set is connected to the seed and cannot
cross the circuit. Each tested open site abuts the invaded set, so none
lies strictly on the far side. This works also from the outer rim,
using the boundary facing the hole. The exploration rule uses revealed
values alone, giving the fresh product law beyond the circuit.
Independent separated fixed-ratio bands each admit a blocking open
circuit with probability bounded below by RSW and Harris. There are
order $\log(b/a)$ such trials for large $b/a$.
\end{proof}

Let $E(B,L)$ denote an open path from a vertex of $B$ to the first
layer at distance at least $L$ from the center $o$, stopped there.
For a deterministic enclosing circuit $T$ let $H(B,T)$ denote an open
path from $B$ to $T$, with the sites of $T$ already open. The starting
site must be open in both conventions. We abbreviate $\{o\}$ by $o$.

\begin{lemma}\label{lem:calibration}
Suppose $o\in B\subset\{|z-o|\le u\}$, $\delta\ll u\ll R$,
$5R<1$, and $T$ and its interior lie in the planar patch with all
sites of $T$ farther than $5R$ from $o$.
Uniformly in $B$ and $T$,
\begin{equation}\label{eq:calibration}
 \mathbb P(H(B,T))=
 \mathbb P(H(o,T))\,\frac{\mathbb P(E(B,1))}{\pi_\delta(1)}
 \left(1+O((u/R)^c)\right).
\end{equation}
The two probabilities in the quotient are whole-plane probabilities.
The same comparison holds if hitting $T$ is replaced on both sides by
reaching an ordinary outer layer at $L>5R$.
\end{lemma}

\begin{proof}
Compare the two laws conditioned on $E(o,R)$ and $E(B,R)$.
Reveal sites in the same adaptive order, using one fresh uniform
variable per site for both laws. After each history the next open
probability is at least $1/2$ in either law by Harris applied to the
remaining increasing conditioning event. This sequential sampling
preserves both marginals, since each update uses its own conditional
law and the order depends only on past uniforms. Indeed the conditional mean of any bounded observable of one sample given its revealed values is a martingale in the joint exploration history, since the chosen next site has the prescribed conditional distribution. The indicators of
uniforms below $1/2$ give an independent lower configuration.

Use Lemma~\ref{lem:frontier} in this lower configuration from $2u$
out to $R/2$. On success the circuit is open in both samples. Reveal
the remaining interiors up to it. Each start must reach the circuit,
and in either law the exterior is now product conditioned just on
the circuit reaching the $R$-layer. Couple these exteriors identically.
The two target events agree.

The error on failure must be relative even for a rare target. Let $J$
ask for a path to the target outside radius $3R/2$ starting somewhere
between $3R/2$ and $2R$. This is necessary, by last exit, and its sites
are fresh on failure since the conditioning stops at $R$. The two
conditional target probabilities therefore differ by at most
$2C(u/R)^c\mathbb P(J)$. Each is at least $c'\mathbb P(J)$. Indeed,
in the original product law add to $E(\cdot,R)$ and $J$ an open circuit
between $R/2$ and $3R/4$, another between $5R/2$ and $3R$, and a radial
open crossing through both annuli. These connect the two paths at
bounded cost by Harris and RSW. The argument uses the same last-site
convention throughout each comparison. Since hitting the target
implies reaching the $R$-layer, the ratio for the two starts equals
the ratio at $R$ up to relative error $O((u/R)^c)$. Applying this
also to the ordinary unit layer eliminates that ratio.
\end{proof}

Write $A_\delta(t,L)=\mathbb P(E(B_t,L))$, where $B_t$ is the disk
of sites of radius $t$ about $o$.

\begin{lemma}\label{lem:center}
There is a positive nondecreasing function $p$ on $(0,1)$ such that
$A_\delta(t,L)\to p(t/L)$ at its continuity points. For $L,s>0$,
\begin{equation}\label{eq:center}
 \lim_{\delta\downarrow0}\frac{\pi_\delta(L)}{\pi_\delta(1)}=L^{-x},
 \qquad
 \lim_{t\downarrow0}\frac{p(st)}{p(t)}=s^x .
\end{equation}
Both limits are locally uniform in the multiplier.
\end{lemma}

\begin{proof}
Scale the outer radius to one. For fixed $t$ and small $\epsilon$,
put fine finite nets on the circles of radii $t$ and $1$ and test all
pairs, one from each net, in a larger square. Take terminal sizes much
smaller than $\epsilon$ and net spacings much smaller than the terminal
margins. An arm gives one of the tests by cutting at the circles,
and a successful test gives an arm from $t+\epsilon$ to $1-\epsilon$.
The finite union has a limit by the network input. Thus the upper
envelope over meshes tending to zero at $t$ is at most the lower
envelope at any strictly larger ratio, by rescaling. Take the lower
envelope for $p$. Monotonicity gives the claimed convergence except
possibly at countably many points, and RSW gives positivity.

For fixed $R<\min(L,1)/6$, Lemma~\ref{lem:calibration} gives
\begin{equation}
 \frac{\pi_\delta(L)}{\pi_\delta(1)}
 =\left(1+O_L(t^c)\right)\frac{A_\delta(t,L)}{A_\delta(t,1)}.
\end{equation}
At common continuity points $t,t/L$ the last quotient tends to
$p(t/L)/p(t)$, bounded above and below by positive constants depending
only on $L$ by fixed-ratio RSW extension. Such extension follows by
joining the shorter arm to a radial crossing with an intervening open
circuit and using Harris. Taking arbitrarily small such $t$ proves
existence of a positive finite limit $\tau(L)$ on the left. Scaling
the mesh by $1/L$ shows that $\tau(LL')=\tau(L)\tau(L')$. It is
nonincreasing, hence $\tau(L)=L^{-\xi}$ for some $\xi\ge0$.

In particular $a(N)=\pi_{1/N}(1)$ satisfies $a(2N)/a(N)\to2^{-\xi}$.
Telescoping along powers of two and using monotonicity gives
$a(N)=N^{-\xi+o(1)}$. Theorem~1.1 of Lawler, Schramm and Werner
\cite{LSW} identifies $\xi=5/48$ for triangular sites. Their
circle convention is bracketed by changing the radius by one mesh.
This use of the exponent requires no leading amplitude.

We have proved the second limit for $s=1/L$ along common continuity
points. For arbitrary small $t$ choose $s_-<s<s_+$ and continuity
arguments $t_-<t<t_+$ sufficiently close that
$s_-t_+<st<s_+t_-$. Choose them also with $s_-t_+$ and $s_+t_-$
continuity points. The ratio lies between $p(s_-t_+)/p(t_+)$ and
$p(s_+t_-)/p(t_-)$. Let the two multipliers tend to $s$.
Monotonicity in the multiplier and continuity of the limiting powers
give local uniformity in both assertions.
\end{proof}

\subsection{Putting planar tests on the same surface}

Consider two presentations on the same conformal surface, using a
conformal identification if necessary. Remove small neighborhoods of
the union of their exceptional sets. In both meshes the probability
that a cluster meeting a marked neighborhood penetrates the removed
region can be made arbitrarily small. Indeed choose first disjoint
outer neighborhoods away from the marks, then sufficiently many
separated bands inside each. Independence and the common positive
lower bound give the assertion for the region inside the innermost
bands. Retain a buffer of regular charts around the resulting compact
core, shrinking the removed disks further if necessary.

\begin{lemma}\label{lem:atlas}
On a buffered regular core, the fields on any fixed finite list of
small disks have a common joint limiting law in the two presentations.
A fixed finite list of the interior network tests in either set of
coordinates converges jointly with its fields.
\end{lemma}

\begin{proof}
Pass to a subsequence to fix limiting lattice directions and shift
origins by $O(\delta)$ to fix phases. Rotate the moving coordinates by $o(1)$ if necessary to fix directions exactly. Use fixed testing domains compact
in the images of larger moving charts. Limits of the individual
fields are the planar fields. For consistency take a subsequential
joint limit and realize almost sure convergence in the product of
the field spaces. A crossed limiting quad compact in an overlap
has crossed approximants in the first chart. Transport them through
the moving transitions. They are crossed in the second chart by
the very same hexagons and converge to the transported quad, by
local uniform convergence of maps and inverses. Closedness under
limits of crossed quads gives one inclusion of the restrictions.
Reversing the charts gives equality. This avoids any continuity
assumption on indicators of moving quads.

Cut the core with its buffer into finitely many small open cells
apart from their seams, each cell lying with room in charts of both
atlases. Use piecewise smooth seams with finite intersections, for
example a fine triangulation subdivided into arcs and taken transverse
to the boundaries of the testing disks. One can perturb the larger
disk boundaries or exhaust from within. Any finite list of compact
internal restrictions in distinct cells uses disjoint variables for
all sufficiently fine meshes. Thus the cell fields are independent
by restriction continuity and exhaustion. In each disk, the
factorization theorem of Schramm and Smirnov \cite[Theorem 1.19]{SS}
makes the field measurable from its restrictions to the cut cells. One may apply it successively to simple arcs, ending each new cut at the earlier cuts.
Those restrictions are already given by the cell fields on the
overlaps. The joint law of the disk field and its restrictions is
the same in the two conformal atlases by \cite[\S2.3]{GPSpiv}.
Its measurable reconstruction therefore agrees almost surely for
the common independent cell fields. This determines the joint law
on all the disks. The network assertion follows from the fixed
planar tests above, each a function of its own limiting field.
\end{proof}

The next construction uses nodes on curves. This saves one power of
the resolution in the number of places where a false connection
could occur. Fix disjoint circles of radius $\rho$ in the first
developments about the marks and use the same curves on $X$ in both
presentations.

\begin{lemma}\label{lem:graph}
For sufficiently small fixed $\rho$ and a fixed buffered core
containing the circles, there is a common finite random graph with
nodes on the circles and on a fine triangulation of the core.
It can be coupled to both meshes with the following properties,
apart from arbitrarily small absolute errors in the mesh limsup.
\begin{enumerate}
\item An open path in the core between two different circles gives
a graph connection between nodes of these circles.
\item Each graph connection before wiring is realized, for nodes
in a nontrivial component, by an open path with endpoints within
$Cr$ of the indicated nodes.
\end{enumerate}
Here $r$ can be chosen arbitrarily small. In the first assertion a
given contact can use the same nearest node for all paths through it.
\end{lemma}

\begin{proof}
Take $h$ small compared with $\rho$, the buffer and the circle
separations. On disks of radius $1000h$ both limiting developments,
scaled by their length factor at the center, are $1.05$-bilipschitz
in the fixed conformal metric. Use a triangulation with cell diameter
less than $h/10$ on a slightly enlarged core. On its edges and on the
circles take nodes with spacing below $r/2000$, using $O_h(1/r)$
nodes for $r\ll h$. Test all pairs with distance in $[h/2,11h]$.

For each pair use three levels $j=0,1,2$ of the planar test. In the
scaled chart at the geodesic midpoint, choose grid squares about
its image with half-widths close to $10\cdot 2^j h$ and dyadic
terminal sizes in $[64^j r,2\cdot64^j r]$. The grid for the outer
square can be taken sufficiently fine to round its center and sides
with negligible error. Fix these choices in the limiting charts
before taking the mesh limit. Use levels $0,2$ in each presentation,
and for level $1$ use just the first limiting field to define the
graph. All tests for this pair are inside one larger disk. Successive
outer squares nest with room even after rotation since
$1.05^2\sqrt{2}<2$. The terminal margins and factor $64$ give strict
nesting there as well. Take $r/h$ sufficiently small for the insets
and separation thresholds. By transport of a witnessing quad in the
common field, success at either lower test forces the graph edge,
and that edge forces both upper tests. By Lemma~\ref{lem:atlas} we
can couple the finite discrete lists to their limiting lists with
error tending to zero, then sample each full lattice conditionally
on its list. Positions differ by $o(r)$ at fixed $h,r$.

Cut a physical path starting at a circle contact whenever it reaches
displacement $3h$ from the last cut, choosing the new cut on a grid
edge between displacements $2h$ and $3h$ before that first passage.
Such a cut exists by the cell diameters. Merge the final remainder
with the preceding piece if its endpoint displacement is below $h$.
Every piece has endpoint displacement between $h$ and $6h$ and
stays within $6h$ of its start. Round cuts to their nearest nodes,
using incident sites for cuts through lattice edges. The pieces fit
the lower tests since $1.05(6+3)<10$ in midpoint coordinates.
Thus they give the required graph walk.

Conversely each upper witness ends within $Cr$ of its node and
extends at least $h/4$ from it. If two such arms fail to join inside
distance $h/3$, there are four alternating arms between comparable
multiples of $r$ and $h$. Indeed restrict to a round chart annulus
from outside the end neighborhoods to just inside distance $h/5$.
Stop each arm at its first outer hit and take its last inner exit before that hit. This gives disjoint open crossings.
In each of the two sectors between them there must be a closed
crossing from inner to outer boundary, since an open join there
would connect the arms locally. This is planar site duality on the
triangulation, with a layer of slack at both rims. The four-arm
estimate costs $o_h(r)$ per node in the mesh limsup. The union bound
over nodes tends to zero with $r$. All incidences at each node
can therefore be joined simultaneously, independently of the length
of the walk.
\end{proof}

\subsection{Returning to exact marked partitions}

\begin{proof}[Proof of the comparison in Theorem~\ref{thm:intrinsic}]
Assume $|I|\ge2$ since the other cases are immediate. In either
presentation let $\nu_\delta$ denote the law restricted to partitions
without singletons, divided by $\pi_\delta(1)^{|I|}$. Its total mass
is bounded. Indeed each point must send an arm to a fixed local
radius, and these arms are independent in disjoint disks. Apply
Lemma~\ref{lem:center}.

Wire all nodes belonging to each individual circle of
Lemma~\ref{lem:graph} together and read off the partition of the
circles. Call the resulting common subprobability $\mu$, retaining
only partitions without singletons. Write $s_i$ for the dilation from
the first development to the one under consideration at $a_i$,
so $s_i=1$ in the first presentation. In the actual moving coordinates
about each marked vertex take disks with radii
\begin{equation}
 t_i^\pm=s_i\rho(1\pm b),\qquad
 \sqrt{\rho}<b<2\sqrt{\rho}.
\end{equation}
Choose $b$ so that the finitely many arguments in both presentations
are continuity points of $p$. The two disks strictly bracket the
transported circle, including the $Cr$ neighborhoods of its nodes.
Indeed the limiting holomorphic map has Taylor error $O(\rho^2)$,
then we take $r$ small, and only then the mesh small.

Search from outside for an open circuit around each marked vertex in
the local annulus $[\rho^{2/3},\rho^{1/3}]$. By
Lemma~\ref{lem:frontier} the failure probability is $O(\rho^c)$.
On success reveal everything exterior to the circuits, retaining
independent fresh interiors. Record the partition of the circuits by
exterior open connections. This partition is unchanged by allowing
interior detours, since any such detour can be replaced along an open
circuit. For each sign let $S^\pm$ require successful searches, an
exterior partition without singletons, and an open attachment from
each corresponding disk to its circuit. Let $\lambda_\delta^\pm$ be
the sublaw of the exterior partition on $S^\pm$.

Apart from the absolute graph and exceptional-set errors, on $S^-$
the graph gives precisely this partition. For each mark choose a
contact where the small-disk attachment crosses its circle. Two
such contacts joined via their circuits are joined in the graph
by cutting their path. Conversely any graph leg between distinct
circles, without intermediate wiring, gives an open path from within
the two larger disks. It must meet both corresponding circuits,
so it cannot create an extra join. This converse also shows that on
successful searches graph survival implies $S^+$. We only use the
latter implication for total mass. Writing $\Omega$ for all retained
partitions, for any $A\subseteq\Omega$ we have
\begin{equation}\label{eq:labels}
 |\mu(A)-\lambda_\delta^-(A)|
 \le \lambda_\delta^+(\Omega)-\lambda_\delta^-(\Omega)
       +e_\delta+C\rho^c\prod_i A_\delta(t_i^+,1).
\end{equation}
Here $e_\delta$ bounds the absolute errors. For the last term,
graph survival off these errors forces an arm from each larger disk
to a fixed positive radius even if a search failed. The increasing
event of these arms and the decreasing search failure have joint
probability at most the product by Harris, in the physical mesh
marginal. The arms are independent and fixed-ratio extension bounds
their product by $C\prod_i A_\delta(t_i^+,1)$. Likewise the discarded
normalized point mass from search failure is $O(\rho^c)$, using that
having no singletons is increasing. Neither argument conditions on
an exact partition.

On successful searches the point event requires exactly the same
exterior partition and the point attachments. Given the exterior,
apply Lemma~\ref{lem:calibration} independently inside each circuit
with $R=\rho^{3/4}$. The targets are farther than $5R$ and
$t_i^\pm/R=O(\rho^{1/4})$. Thus, decreasing $c>0$ if necessary,
\begin{equation}
 \lambda_\delta^\pm(A)
  =\left(\prod_i A_\delta(t_i^\pm,1)\right)
       \left(\nu_\delta(A)+O(\rho^c)\right).
\end{equation}
Set $D^\pm=\prod_i p(t_i^\pm)$. By \eqref{eq:labels} and bounded
normalized mass,
\begin{equation}
 \limsup_{\delta\to0}\sup_A
 \left|\frac{\mu(A)}{D^-}-\nu_\delta(A)\right|
 \le C\left(\frac{D^+}{D^-}-1+
        \rho^c\frac{D^+}{D^-}+
        \frac{\limsup_{\delta\to0}e_\delta}{D^-}\right).
\end{equation}
First choose $\rho$ small. The first two errors become small by
Lemma~\ref{lem:center}. With both positive divisors now fixed, choose
the exceptional bands, the core, $h$, then $r$ so that the last error
is small in both presentations. Only fixed finite test lists enter
the mesh limit.

Comparing two mesh sequences in the same presentation gives the
Cauchy criterion in total variation. Indeed any two sequences
violating a fixed tolerance would still do so along subsequences
with convergent lattice directions. For two presentations the
second $D^-$ divided by the first tends to $\prod_i s_i^x$ as
$\rho\downarrow0$. The same $\mu$ works for both, so the limiting
measure in the second development acquires the reciprocal factor.
This proves \eqref{eq:intrinsic} and the change of frames. Equivalently
one can divide at each mark by the plane arm to radius
$|(dw_i/dz_i)(a_i)|$ in the development, by \eqref{eq:center}.

For positivity, connect the marks of each proposed block by an
embedded tree avoiding the exceptional points and other blocks.
These trees can be drawn successively, since each has a small closed
disk neighborhood and removing finitely many disjoint such disks
leaves the surface connected. Use separate disks for the different
trees. Within each, force open crossings along a finite chain of
thin regular rectangles on each branch, joined by transverse
crossings or small open circuits at junctions. At the marks use an
open circuit in a fixed annulus, joined to the branch, and a point
arm through that annulus. RSW and Harris give a lower bound by a
positive constant times $\pi_\delta(1)^{|I|}$ for these open events.
In disjoint outer collars of the trees force separating closed circuits
at fixed positive cost independently of the open events. This realizes
the exact partition.
\end{proof}

\subsection{Constructing the meshes and varying the surface}

\begin{proposition}\label{prop:lift}
The mesh hypotheses hold on every compact marked Riemann surface.
One can use a meromorphic map to a tetrahedral sphere, unramified
at the marks, with branch values and images of marks off the corners.
In fixed compact regular patches the lifted developments eventually
agree exactly with those of the map.
\end{proposition}

\begin{proof}
Work on one connected component. The boundary of a regular tetrahedron
with the conformal power charts at its corners is a Riemann sphere.
Choose a point $p_0$ away from the marks and take a sufficiently large
pole divisor $Np_0$. Riemann--Roch gives simultaneous arbitrary first
jets at the marks, by subtracting $2\sum_i a_i$ while keeping degree
above $2g-2$, where $g$ is the genus. We can also arrange exact pole
order $N$ since sections with smaller order form a proper subspace.
Choose a meromorphic function with nonzero derivatives at the marks.
A generic spherical identification with the tetrahedron keeps its
critical values and mark images off the four corners. Call the map
$f$. Its pullback metric is flat apart from the preimages of corners
and the ramification points. At local degree $e$ over a regular point
the angle is $2\pi e$, and the power charts recover the original
complex structure.

Subdivide the unit faces at mesh $\delta=1/m$. Move each branch
value in a regular disk of radius $\sqrt{\delta}$ to a nearest grid
vertex by a smooth translation of size $O(\delta)$ cut off in that
disk. Use the translation on the inner half-disk and the identity
near the boundary. Its differential differs from the identity by
$O(\sqrt{\delta})$. Use disjoint disks for distinct branch values.
Apply this postcomposition only on ramified components over each
disk. On every unramified component keep $f$ unchanged, even if
a regular mark maps to the branch value. The maps fit across the
collars and still form a branched covering, since each modified
component maps properly onto the same disk with the same degree
and local power model.

Now all branching lies over grid vertices. Each face interior
and open edge lifts by an ordinary covering. Each sufficiently
small closed face meets at most one exceptional value, at a vertex,
and its lifts there are sectors with the tip adjoined. This gives
equilateral triangulations in the pulled-back metric, with independent
variables at distinct lifted vertices. The length distortion from
the original cone metric is $1+O(\sqrt{\delta})$ by integration in
the developments. In particular the face diameters vanish. The
modified components shrink to the ramification points, so every
fixed compact regular patch eventually has its original developments
and the exact planar lattice, including across face edges. Finite
cone angles give the required barriers. This also allows a common
similarity to set the unit of mesh in prescribed face coordinates.
\end{proof}

\begin{proposition}\label{prop:families}
Suppose smooth metrics representing the marked conformal structures
converge smoothly on a fixed oriented surface. Suppose also that the
marks converge to distinct marks and the frames converge in smooth
local coordinates. Then the measures in \eqref{eq:intrinsic} converge
in total variation.
\end{proposition}

\begin{proof}
We choose covering maps that converge with the metrics. Use the
function with exact pole order $N$ at $p_0$ above, before the
tetrahedral identification. Take convergent local isothermal
coordinates $z_j$ centered at $p_0$. To obtain them, solve the
Dirichlet problem on a slightly larger disk with boundary data the
real part of a limiting isothermal coordinate and integrate the
harmonic conjugate differential. Smooth elliptic estimates give
convergence and a nonvanishing derivative on a smaller disk.

The bundles $\mathcal O_j(Np_0)$ can be smoothly identified with
the limiting bundle by identifications tending to the identity
in these trivializations. On a fixed annular overlap the ratios
of the transitions given by the $N$th powers of the coordinates
tend smoothly to one. Split the small logarithm of this ratio by
a partition of unity and exponentiate to obtain the identifications.
Identify the bundles of $(0,1)$-forms by projection as well. The
resulting Cauchy--Riemann operators $D_j$ converge in smooth
coefficients to $D$. Since $N>2g-2$, Serre duality gives zero
cokernel for $D$. Compact elliptic theory supplies a bounded
right inverse $R:L^2\to H^1$. For the limiting holomorphic section
$s$ defining the function, put
\begin{equation}
 s_j=s-R(D_jR)^{-1}D_js .
\end{equation}
Indeed $D_jR$ tends to the identity in operator norm on $L^2$.
Then $D_js_j=0$ and $s_j\to s$ in $H^1$, hence smoothly by elliptic
estimates on the difference. Nonvanishing at the pole persists.
Dividing locally by $z_j^N$ and using the reciprocal near the pole
gives smooth convergence as maps to the sphere.

After the same tetrahedral identification, all critical points and
corner preimages stay near the corresponding finite limiting sets,
away from the marks. On compact subsets of their complement the
developments converge smoothly. For each $j$ choose a mesh from
Proposition~\ref{prop:lift} fine enough that the normalized measure
in the given frames is within $1/j$ of its limit on that surface.
Also require mesh, background face diameters and mark errors below
$1/j$, and the modified components within distance $1/j$ of the
critical set of that map. This is possible separately at each $j$.
The resulting diagonal sequence meets the moving-chart hypotheses
for the limiting surface, since the bands are fixed before taking
$j\to\infty$ and the limiting cones have finite angles. The mark
length factors converge as well. The comparison already proved
and the triangle inequality give the result.
\end{proof}

\begin{remark}
The diagonal choice proves continuity of already defined densities.
The comparison itself takes the mesh limit for every admissible
sequence. It uses neither a convergence rate uniform in moduli nor
any assertion at a singular limiting surface.
\end{remark}

\section*{AI assistance}
AI tools were used to develop the proofs, search the literature, carry out separate informal checks of the arguments and draft the manuscript. These checks do not constitute peer review or formal verification.

\end{document}